\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=25mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable}
\usepackage{microtype}
\usepackage{mathrsfs}
\usepackage{xurl}
\usepackage[hidelinks,pdfauthor={Robert Barritz},pdftitle={A sharp smoothability threshold in a two-parameter Cauchy family}]{hyperref}
\usepackage{fancyhdr}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\input{glyphtounicode}\pdfgentounicode=1
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\C}{\mathbb C}\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathcal A}
\newcommand{\eps}{\epsilon}\newcommand{\rk}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Sym}{\operatorname{Sym}}\newcommand{\Wr}{\operatorname{Wr}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\supppath}[1]{\texttt{\nolinkurl{#1}}}
\PaperTitle{A sharp smoothability threshold in a two-parameter Cauchy family}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{20 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
We classify smoothability in an explicit two-parameter family of complex local algebras with Hilbert function $(1,d,3)$. The family is defined by the identity slice, the diagonal slice with labels $1,\ldots,d$, and a Cauchy slice obtained from one specified twelve-label seed. Added labels are $13,\ldots,d$; the profile parameter $s\in\C$ and the common mixed coupling $t\in\C^\times$ vary independently. For every $d\ge14$ the normalized negative-tangent operator has full rank $6d$, and every algebra is nonsmoothable. In dimension $13$ precisely $50$ parameter pairs have rank $77$ and are smoothable; all other pairs have rank $78$ and are nonsmoothable. The exceptional pairs are specified by a primitive degree-$25$ polynomial $P(s)$ and $D(s)t^2=A(s)$, with nonvanishing numerator and denominator at every root of $P$. An added-label moment argument and a seed-specific Wronskian certificate explain persistence in unbounded dimension; exact polynomial identities cover the finite bridge. At the exceptions, a finite free polynomial multiplication law and its nondegenerate trace form provide actual smoothings. The count is in parameter space, not in isomorphism classes.
\end{abstract}
\PaperAssuranceStatus{The two classification results are provisional. Claude examined both proofs. GPT independently checked the rank arguments, including the threshold in arbitrary dimension. Claude and Codex ran the smoothing calculation in characteristic zero, and Codex checked associativity by a second method. Finite-field calculations verified the trace at both coupling signs. Two further Claude sessions examined whether readers could reconstruct the arguments. Specialist human examination of the proofs is undocumented.}

\section{The question and the sharp transition}\label{sec:intro}
A small commutator can make a net of quadrics pass a natural necessary smoothability test without deciding whether the associated finite algebra smooths. We study a family in which this ambiguity can be resolved on an entire two-dimensional parameter domain, and in arbitrarily large embedding dimension. Its common mixed coupling is important: it produces rational-function identities linking every added generator to the same fixed core. Those identities eventually force every negative tangent to be a translation. Immediately below the resulting threshold, an exhaustive elimination leaves a finite set of possible smoothings, and an associative family proves that all of them really occur.

Throughout, smoothability means that the algebra is a special fibre of a finite flat family with geometrically reduced general fibre. We work over $\C$. Put
\[
 O=\{1,\ldots,12\},\qquad N=\{13,\ldots,d\},\qquad d\ge13.
\]
The numerical seed is fixed, not generic:
\begin{center}
\small
\begin{tabular}{r*{12}{r}}
\toprule
$i$&1&2&3&4&5&6&7&8&9&10&11&12\\
\midrule
$a_i$&7&29&54&13&69&5&79&46&28&88&31&61\\
$c_i$&$-12$&4&17&$-9$&26&$-13$&2&6&1&$-10$&3&5\\
\bottomrule
\end{tabular}
\end{center}
Set $b_i(s)=-i^2+(i^2+a_i)s$. The symmetric matrix $B=B_d(s,t)$ is specified by every block as follows:
\begin{equation}\label{eq:familyB}
\begin{aligned}
 B_{ii}&=c_i &&(i\in O),\\
 B_{ij}&=\frac{b_j(s)-b_i(s)}{i-j} &&(i,j\in O,\ i\ne j),\\
 B_{iz}=B_{zi}&=\frac{t}{i-z} &&(i\in O,\ z\in N),\\
 B_{zw}&=0 &&(z,w\in N).
\end{aligned}
\end{equation}
The parameters are always independent:
\begin{equation}\label{eq:domain}
 (s,t)\in\C\times\C^\times.
\end{equation}
In particular no relation $t=sT_d$ is imposed. Such a prescribed line occurs in historical seed data but is not the family classified here.

Let $V=\langle x_1,\ldots,x_d\rangle$ and $W=\langle w_1,w_2,w_3\rangle$. Define the graded algebra
\begin{equation}\label{eq:law}
 \A_d(s,t)=\C1\oplus V\oplus W,\qquad
 x_ix_j=\mu_{ij}=\delta_{ij}(w_1+iw_2)+B_{ij}w_3,
 \qquad W(V+W)=0.
\end{equation}
Thus the three symmetric slices are $I_d$, $\Lambda_d=\diag(1,\ldots,d)$, and $B_d$. An off-diagonal bilinear entry is used once in this convention, without a factor of two. The marks in Section~\ref{sec:chart} show that the Hilbert function is $(1,d,3)$ and the length is $d+4$ at every allowed pair.

The operator $L_d(s,t)$ in the following statements is the $6d$-column normalized negative-tangent operator defined in \eqref{eq:H}--\eqref{eq:rows}. Its kernel is the negative tangent space modulo translations.

\begin{theorem}[Uniform nonsmoothability above the transition]\label{thm:threshold}
For the seed in \eqref{eq:familyB}, the consecutive added labels $13,\ldots,d$, and every independent pair $(s,t)\in\C\times\C^\times$, one has
\[
 \rk L_d(s,t)=6d\qquad(d\ge14).
\]
Every corresponding algebra $\A_d(s,t)$ is nonsmoothable.
\end{theorem}

\begin{theorem}[Complete classification in dimension thirteen]\label{thm:thirteen}
Let $P,A,D\in\Z[s]$ be the normalized polynomials defined in Section~\ref{sec:thirteen} and supplied coefficientwise in the companion file identified in Appendix~\ref{app:coordinates}. Their degrees are $25,22,20$, respectively. The polynomial $P$ is irreducible over $\Q$; both $A$ and $D$ are nonzero at its roots. Define
\begin{equation}\label{eq:exception}
 \mathcal E_{13}=\{(s,t)\in\C\times\C^\times:
       P(s)=0,\ D(s)t^2=A(s)\}.
\end{equation}
This set consists of exactly $50$ distinct complex parameter pairs. On it, $L_{13}$ has rank $77$, and a single explicitly reconstructed law over the finite coefficient algebra in Section~\ref{sec:smoothing} specializes to a smoothing at every pair. On its complement in \eqref{eq:domain}, $L_{13}$ has rank $78$ and $\A_{13}(s,t)$ is nonsmoothable.
\end{theorem}

\begin{center}
\begin{tabular}{llll}
\toprule
Dimension&Parameter set&Normalized rank&Smoothability\\
\midrule
$13$&$\mathcal E_{13}$: $50$ pairs&$77$&Smoothable\\
$13$&$(\C\times\C^\times)\setminus\mathcal E_{13}$&$78$&Nonsmoothable\\
$d\ge14$&All of $\C\times\C^\times$&$6d$&Nonsmoothable\\
\bottomrule
\end{tabular}
\end{center}
These statements make $14$ the sharp uniform threshold for both full normalized rank and nonsmoothability in the stated family. Changing the signs of all added generators transports $t$ to $-t$. In dimension $13$ this is simply $x_{13}\mapsto-x_{13}$, so the $50$ pairs are not asserted to represent $50$ isomorphism classes. Neither theorem classifies the axis $t=0$.

\subsection{Relation to earlier criteria}
Erman--Velasco's $\kappa$-inequalities give necessary conditions for smoothability of regularity-two schemes. Their Theorems~1.3 and~1.4 establish generic nonsmoothability for Hilbert function $(1,d,3)$ and insufficiency of these inequalities in general for $d\ge12$ \cite{EV}. Such ambient results do not determine a specified two-dimensional subfamily. Here $[\Lambda_d,B_d]$ has rank two, and $\kappa=(d,2d+2,d)$ throughout \eqref{eq:domain}; the same invariant occurs on both parts of the dimension-$13$ classification. Cartwright--Erman--Velasco--Viray give an explicit smoothability criterion in the length-eight case $(1,4,3)$ \cite[Theorem~1.3]{CEVV}. The present lengths and fixed slice family are different.

The geometric obstruction used here is Jelisiejew's forward trivial-negative-tangents theorem \cite[Theorem~1.2(1), Theorem~4.5, Corollary~4.7]{Jel}. We establish its family-specific hypotheses rather than using a converse or a generic-reducedness assumption. The author's earlier preprint on simultaneous point splitting \cite{P01} treats connected cores with isolated generators whose mixed products vanish, and presents provisional completed-local-ring and branch statements. In the present punctured-coupling family every old-to-added entry is nonzero. We reuse the marked spectral notation and tangent normalization, with a full derivation below, not the completed-local-ring conclusions of that preprint.

\subsection{Architecture of the proof}
The common kernel frame in Section~\ref{sec:frame} serves both sides of the classification. For $d\ge27$, repeated added-label equations yield a positive discrete moment identity. A seed-specific sign bound for a degree-$45$ Wronskian numerator prevents the required sign changes, so the tangent vanishes. Distinct finite certificates cover $22\le d\le26$, $18\le d\le21$, and $14\le d\le17$; there is no induction obtained by restricting a larger operator to a smaller one.

Why does dimension $14$ enter? In the finite reduction for $13\le d\le17$, the residual matrix has size $10\times(22-d)$. In the space of all matrices of this size, loss of column rank has codimension $10-(22-d)+1=d-11$. This suggests isolated exceptions in a two-parameter family at $d=13$, and avoidance from $d=14$. The family could meet the rank locus in larger dimension. The identities in Section~\ref{sec:finite} decide what actually happens.

In dimension $13$, a specialization-safe reduction gives a $10\times9$ matrix. Its maximal minors become ten quadratics in $t^2$. Their coefficient determinants identify the first coordinate, while a cross product recovers the unique coupling square and proves the converse. A surviving tangent by itself would not prove smoothability. We therefore construct all graded correction terms of a polynomial multiplication law, check every associator, and prove nondegeneracy of its trace form. A nonsquare modulo $19$ shows that the coefficient algebra is a field. One good trace specialization then suffices for all $50$ pairs.

The companion contains executable certificates and exact data, not a parameter sample supporting a universal conclusion. Small certificate lemmas below specify the arithmetic, completeness bounds, and consequences of the large identities. Appendix~\ref{app:map} gives their precise locations.

\section{The marked chart and its negative tangents}\label{sec:chart}
\subsection{Uniform marks and the commutator}
The entries involving the first three old labels satisfy
\[
 B_{1,2}=3-25s,\qquad B_{1,3}=4-\frac{55}{2}s,
 \qquad 10B_{1,3}-11B_{1,2}=7.
\]
Consequently the three quadratic words
\begin{equation}\label{eq:marks}
 Q_1=x_1^2,\qquad Q_2=x_2^2,\qquad
 Q_3=10x_1x_3-11x_1x_2
\end{equation}
have $W$-coordinate vectors $(1,1,-12)$, $(1,2,4)$, and $(0,0,7)$. Their determinant is $7$. Thus $\mu:\Sym^2 V\to W$ is onto for every $s$, including $s=3/25$ and $s=8/55$, where an individual monomial product used in less robust markings vanishes.

Let $r_i=1$ on $O$, $r_z=0$ on $N$, and let $\beta_i=b_i$ on $O$, $\beta_z=t$ on $N$. Then
\[
 [\Lambda_d,B_d]=r\beta^{\mathsf T}-\beta r^{\mathsf T}.
\]
The principal $2\times2$ minor on one old and one added label is $t^2$, so the commutator has rank exactly two. Block elimination using the identity slice gives middle $\kappa$-rank $2d+\rk[\Lambda_d,B_d]=2d+2$ and outer ranks $d$. This meets the necessary $\kappa_1\le2d+3$ inequality \cite{EV}; it does not distinguish the fibres in Theorem~\ref{thm:thirteen}.

For $t\ne0$ the nonzero graph of $B_d$ contains the complete bipartite graph on $O\sqcup N$ and is connected. An endomorphism self-adjoint for all three slices is symmetric by $I_d$, diagonal by the simple spectrum of $\Lambda_d$, and scalar by this connected graph. We use this observation in two different correction calculations.

\subsection{Why multiplication laws compute the embedded tangent}
Write $S=\C[x_1,\ldots,x_d]$ and $I_{\A}=\ker(S\to\A_d)$. The unit, the generators, and the three words \eqref{eq:marks} are a basis of $S/I_{\A}$. In the open Hilbert chart where these words remain a basis, an embedded flat deformation gives a unital commutative associative multiplication law in that basis with the three word identities imposed. Conversely, such a law gives a surjection from the polynomial algebra, because the marked words and generators span the whole module. These constructions are inverse and preserve the grading at the original point. Thus the chart tangent is $\Hom_S(I_{\A},\A_d)$, not a quotient in abstract deformation theory.

A weight-$-r$ first-order law change lowers the sum of input degrees by $r$ and satisfies linearized associativity and the marks. The unit is fixed. We first remove weights below $-1$.

\begin{lemma}[Higher negative weights]\label{lem:higher}
For every pair in \eqref{eq:domain},
\[
 \Hom_S(I_{\A},\A_d)_k=0\qquad(k\le-2).
\]
Without imposing the marks, the homogeneous weight-$-2$ law-change kernel consists exactly of the three scalar changes of the quadratic basis; the corresponding kernels in weights $-3$ and $-4$ are zero.
\end{lemma}
\begin{proof}
In weight $-2$ the only possible values are
\[
 h(v_1,v_2)=a(v_1,v_2)1,\quad h(v,w)=T_wv,\quad
 h(w,w')=C(w,w')\in W.
\]
The $V,V,W$ associator reads
\begin{equation}\label{eq:weighttwo}
 a(v_1,v_2)w+C(\mu(v_1,v_2),w)=\mu(v_1,T_wv_2).
\end{equation}
Its left side is symmetric in $v_1,v_2$, so $T_w$ is self-adjoint for every slice. The preceding observation gives $T_w=\lambda(w)\operatorname{Id}$. On three vectors, associativity becomes
\[
 q(v_1,v_2)v_3=q(v_2,v_3)v_1,
 \qquad q=a+\lambda\circ\mu.
\]
Choosing independent $v_1,v_3$ and varying the vectors forces $q=0$. Hence $a=-\lambda\circ\mu$. Equation~\eqref{eq:weighttwo} then determines
$C(u,w)=\lambda(w)u+\lambda(u)w$. To see these three changes of quadratic basis explicitly, put $U(w)=w+\eps\lambda(w)1$ and fix $1$ and $V$. Transporting the product by $(x,y)\mapsto U^{-1}(U(x)U(y))$ gives exactly the displayed signs at first order. The marked products force $a$ to vanish on three combinations whose $\mu$-images span $W$, so $\lambda=0$, and then $a=C=0$.

In weight $-3$ the possible values are $h(v,w)=b(v,w)1$ and $h(W,W)=C(W,W)\subset V$. The same associator is
$C(\mu(v_1,v_2),w)=b(v_2,w)v_1$. Symmetry and independent vectors give $b=0$, and surjectivity of $\mu$ gives $C=0$. In weight $-4$ only scalar $h(W,W)$ remains, and it vanishes on $\mu(V,V)\times W$. Lower weights have no allowed binary coefficient slots.
\end{proof}

\subsection{Weight minus one and the exact row convention}
In weight $-1$, the only nonunit slots are $h(V,V)\subset V$ and $h(V,W)\subset W$. The quadratic words in \eqref{eq:marks} fix the lifts of $W$ in the marked chart. For the calculation it is easier to choose lifts using the first slice.

\paragraph{Change-of-lifts lemma.} For $D\in\Hom(W,V)$ let $U(w)=w+\eps D(w)$ and fix $1,V$, with $\eps^2=0$. In the transported law $U^{-1}(U(\cdot)U(\cdot))$ the changes are
\[
 h^D(v,v')=h(v,v')-D\mu(v,v'),\qquad
 h^D(v,w)=h(v,w)+\mu(v,Dw).
\]
The $w_1$ component added to $h(v,w)$ is $\langle v,Dw\rangle$ for the identity slice. Thus each $w$ determines a unique $Dw$ that kills this component for all $v$. Conversely, on the three marked words the first formula subtracts $D$ applied to their three independent $W$-vectors. Specifying the marked values therefore also determines $D$ uniquely. The $3d$-dimensional change-of-lifts action is free, and each choice meets each orbit once. In the representative with zero first component write
\[
 h(x_i,x_j)=\sum_k H_{ijk}x_k,\qquad
 h(x_i,w)=\sigma_i(w)w_2+\tau_i(w)w_3.
\]
For $m_\eps=m+\eps h$, the coefficient of $\eps$ in the left bracketing is
\[
 [\eps]\,m_\eps(m_\eps(x_i,x_j),x_k)
 =\mu(h(x_i,x_j),x_k)+h(x_k,\mu_{ij}).
\]
Its $w_1$ coordinate is $H_{ijk}$. The other two coordinates are $E_{ij\mid k}$ and $\Phi_{ij\mid k}$ below. Subtracting the corresponding coordinates for the other two bracketings gives the associator equations. The first-slice comparisons make $H$ fully symmetric. A compensated translation by $\eps a$ has
\begin{equation}\label{eq:translations}
\begin{aligned}
 H_{ijk}&=a_i\delta_{jk}+a_j\delta_{ik}+a_k\delta_{ij},\\
 \sigma_i&=(-ia_i,a_i,0),\qquad
 \tau_i=(-(Ba)_i,0,a_i).
\end{aligned}
\end{equation}
Indeed translating the generators first gives $a_ix_j+a_jx_i$ in $h(x_i,x_j)$ and $a_iw$ in $h(x_i,w)$; the unique quadratic-basis adjustment adds $\delta_{ij}a$ and subtracts $\mu(x_i,a)$ times the $w_1$ coordinate. In particular $H_{iii}=3a_i$. Imposing $H_{iii}=0$ removes precisely the $d$ translations.

For a sorted triple $i\le j\le k$ with $i<k$, the extreme second-slice comparison determines
\begin{equation}\label{eq:H}
 H_{ijk}=\frac{\sigma_i(\mu_{jk})-\sigma_k(\mu_{ij})}{k-i},
 \qquad H_{iii}=0.
\end{equation}
Extend this tensor by symmetry. Define
\begin{equation}\label{eq:pairings}
 E_{ij\mid k}=kH_{ijk}+\sigma_k(\mu_{ij}),\qquad
 \Phi_{ij\mid k}=\sum_{\ell=1}^{d}B_{k\ell}H_{ij\ell}
                      +\tau_k(\mu_{ij}).
\end{equation}
For each lexicographically ordered sorted triple, the four rows of $L_d$ are, in order,
\begin{equation}\label{eq:rows}
 E_{ij\mid k}-E_{ik\mid j},\quad
 \Phi_{ij\mid k}-\Phi_{ik\mid j},\quad
 E_{ij\mid k}-E_{jk\mid i},\quad
 \Phi_{ij\mid k}-\Phi_{jk\mid i}.
\end{equation}
Zero rows are retained. There are $4\binom{d+2}{3}$ rows; columns are the six entries of $(\sigma_i,\tau_i)$ at each increasing label. The contraction in \eqref{eq:pairings} always runs over the actual $d$ labels. For $d=13$, the third row vanishes for each of the $455$ triples by \eqref{eq:H} (for $i=k$ the bracketings coincide). Beyond these rows the diagonal triples contribute $3\cdot13$ zeros, the triples $i=j<k$ contribute $\binom{13}{2}$, and $i<j=k$ contribute $2\binom{13}{2}$. This accounts for $728$ rows. Modulo $1039$, at $(s,t)=(3,7)$ exactly $728$ rows vanish and the rank is $78$. At the exceptional reduction $(1024,985)$ the rank is $77$. These two evaluations give reader checks on the row convention. Other weight-$-1$ associators vanish by degree. All eliminated denominators are fixed nonzero label gaps.

\begin{proposition}[The tangent test]\label{prop:tangent}
On \eqref{eq:domain},
\begin{equation}\label{eq:tangentdim}
 \dim\Hom_S(I_{\A},\A_d)_{<0}=d+\dim\ker L_d(s,t).
\end{equation}
If $L_d(s,t)$ has rank $6d$, the algebra $\A_d(s,t)$ is nonsmoothable, both embedded and abstractly.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:higher}, the unique quadratic-basis gauge, \eqref{eq:translations}, and the elimination \eqref{eq:H} identify the remaining negative tangent space modulo translations with $\ker L_d$. This proves \eqref{eq:tangentdim}. Full rank means trivial negative tangents. The scheme is finite, homogeneous, supported at the origin of $\mathbb A^d_\C$, and has length $d+4>1$. Jelisiejew's forward theorem therefore excludes embedded smoothability \cite{Jel}.

For an abstract finite flat smoothing, work locally on its base at the special fibre and lift the $d$ generators. The unit, these lifts, and their three polynomial words reduce to the fixed basis. Nakayama's lemma and finite flatness make them a basis after shrinking. They generate the family as an algebra, giving an embedded smoothing in relative $\mathbb A^d$, a contradiction.
\end{proof}

\section{One common kernel frame}\label{sec:frame}
The chart
\begin{equation}\label{eq:chart}
 u=1/t,\qquad v=s/t,\qquad (s,t)=(v/u,1/u)
\end{equation}
is a bijection from \eqref{eq:domain} to $u\ne0$. Scale the third slice to $B'=uB$. Its old diagonal is $uc_i$, mixed entries are $1/(i-z)$, and old profile is
\[
 f_i(u,v)=-ui^2+v(i^2+a_i).
\]
Under this scaling, original coordinates satisfy
$\sigma_i(w_3)=u\sigma'_i(w_3)$ and
$\tau_i(w_1)=\tau'_i(w_1)/u$, $\tau_i(w_2)=\tau'_i(w_2)/u$; the other three coordinates agree. The second pairing is unchanged and the primed third pairing is $u$ times the original. These operations are invertible for $u\ne0$.

Put $\gamma_i=\sigma'_i(w_3)$. Here is a representative mixed-row calculation, which explains why no difference of old profiles need be inverted. For $i<j$ in $O$ and $z\in N$, substitution in the first comparison of \eqref{eq:rows} gives
\begin{equation}\label{eq:mixedworked}
 E'_{ij\mid z}-E'_{iz\mid j}
 =\frac{-(\gamma_i-\gamma_j)+(f_i-f_j)\gamma_z}{z-i}.
\end{equation}
Indeed $(z-j)H_{ijz}$ contributes $-\gamma_i/(z-i)$, the two $B'_{ij}$ terms combine to $(f_i-f_j)\gamma_z/(z-i)$, and the remaining term is $\gamma_j/(z-i)$. For $i\in O$ and $z<w$ in $N$, \eqref{eq:H} gives $H'_{izw}=\gamma_w/((z-i)(w-i))$. The comparison
\[
 E'_{iz\mid w}-E'_{iw\mid z}
 =(w-z)H'_{izw}-\frac{\gamma_w}{z-i}+\frac{\gamma_z}{w-i}
 =\frac{\gamma_z-\gamma_w}{w-i}
\]
forces $\gamma_z=\gamma_w$. For a single added label that last assertion is vacuous. Thus every kernel vector lies uniquely in the frame
\begin{equation}\label{eq:frame}
 \gamma_z=\nu\quad(z\in N),\qquad
 \gamma_i=\rho+\nu f_i\quad(i\in O).
\end{equation}
Retain the five other coordinates at each label in the order
$(\sigma'_i(w_1),\sigma'_i(w_2),\tau'_i(w_1),\tau'_i(w_2),\tau'_i(w_3))$,
then append $\rho,\nu$. This gives $5d+2$ columns. The left inverse reads $\nu=\gamma_{13}$ and $\rho=\gamma_1-\nu f_1$. If $F_d$ denotes the frame map, rank-nullity gives the pointwise identity
\begin{equation}\label{eq:frameoffset}
 \rk L_d=(d-2)+\rk(L'_dF_d)\qquad(u\ne0).
\end{equation}
No $s$, profile difference, or parameter polynomial has been divided out. In particular $s=0$ and all old-profile coincidences are retained.

We shall use the following elementary principle repeatedly. A sequence of nonzero rational constant pivots preserves rank with a fixed offset at every specialization. After those pivots, flatten each polynomial row by its column and monomial. If the resulting coefficient vectors have a basis over $\Q$, every original row is a \emph{constant rational} combination of that basis. Hence their evaluated row spans agree for every $(u,v)$. An equality of row spaces only over $\Q(u,v)$ would not suffice.

\section{Why full rank persists in unbounded dimension}\label{sec:tail}
We first give the argument for $d\ge27$. This explains the mechanism behind the all-dimensional result before the finite bridge is supplied.

\subsection{Interpolation at the added labels}
Use the original, unprimed variables and put
\[
 e_a=\sigma_a(w_2),\quad p_a=\sigma_a(w_1)+ae_a,
 \quad\gamma_a=\sigma_a(w_3),\quad g_a=\tau_a(w_3).
\]
The mixed equations give a common $\gamma_z=\eta$ on $N$, and
\begin{equation}\label{eq:Cprofile}
 C_i:=t\gamma_i=\alpha+\eta b_i\qquad(i\in O)
\end{equation}
for some $\alpha$. The normalization \eqref{eq:H} gives, for the indicated distinct labels,
\begin{equation}\label{eq:Hmixed}
\begin{aligned}
 H_{zzi}&=e_i+\frac{p_i}{z-i}+\frac{\eta t}{(z-i)^2},&
 H_{zwi}&=\frac{\eta t}{(z-i)(w-i)},\\
 H_{iiz}&=e_z-\frac{p_z+\eta B_{ii}}{z-i}-\frac{C_i}{(z-i)^2},&
 H_{ijz}&=-\frac{C_i}{(z-i)(z-j)}-\frac{\eta B_{ij}}{z-i},\\
 H_{zzw}&=e_w+\frac{p_w}{z-w}.&&
\end{aligned}
\end{equation}
The expression for $H_{ijz}$ is symmetric in $i,j$ because
$C_i-C_j=\eta(b_i-b_j)$. For example the general repeated-label formula underlying these identities is
\[
 H_{aab}=e_b+
 \frac{p_b+\gamma_b B_{aa}-\gamma_a B_{ab}}{a-b}
 \qquad(a\ne b).
\]

For distinct old $i<j$ and added $z$, the numerator in \eqref{eq:H} is $\gamma_i B_{jz}-\eta B_{ij}=-C_i/(z-j)-\eta B_{ij}$. For $i<z<w$ it is $-\eta B_{iz}=\eta t/(z-i)$, since $B_{zw}=0$. These two substitutions give the distinct-label cases of \eqref{eq:Hmixed}.

Fix $w\in N$ and let $z\ne w$ be another added label. Only old labels occur in the contractions against rows $w$ and $z$ of $B$. For each $i\in O$, put $a=z-i$ and $b=w-i$. Its contribution to $\Phi_{zz\mid w}-\Phi_{zw\mid z}$ is
\[
 -\frac{t}{b}\left(e_i+\frac{p_i}{a}+\frac{\eta t}{a^2}\right)
 +\frac{t}{a}\frac{\eta t}{ab}
 =-\frac{t}{b}\left(e_i+\frac{p_i}{a}\right).
\] Substituting \eqref{eq:Hmixed} leaves
\begin{equation}\label{eq:addedrepeat}
 \tau_w(w_1+zw_2)
    =t\sum_{i\in O}\frac{e_i+p_i/(z-i)}{w-i}
       \qquad(z\in N\setminus\{w\}).
\end{equation}
Let $\mathscr D(X)=\prod_{i=1}^{12}(X-i)$. The difference of the two sides as a function of $z$ is affine plus twelve simple-pole terms. Multiplication by $\mathscr D(z)$ gives a polynomial of degree at most $13$. At least fourteen distinct values of $z$ are available. The polynomial is identically zero. Hence the rational difference has zero residue at every old label, giving
\begin{equation}\label{eq:oldpzero}
 p_i=0\qquad(i\in O).
\end{equation}
This is the step requiring fifteen added labels. It is a polynomial identity argument, not an asymptotic estimate in $d$.

\subsection{A single rational function and its moments}
Put $\delta_z=e_z-g_z$ and $\mathcal C(X)=\sum_{i\in O}C_i/(X-i)$. For distinct $z,w\in N$ and $i\in O$, a second mixed comparison yields
\begin{equation}\label{eq:deltaidentity}
\begin{aligned}
 \frac{(z-i)(w-i)}{t}(\Phi_{iz\mid w}-\Phi_{iw\mid z})
 ={}&(i-z)\delta_z+p_z+\mathcal C(z)\\
 &-(i-w)\delta_w-p_w-\mathcal C(w).
\end{aligned}
\end{equation}
For clarity, the five terms of the first scaled contraction before subtraction are
\[
 -(z-i)e_z-(w-i)g_w+p_z
 +\eta(w-i)\sum_{j\in O}\frac{B_{ij}}{w-j}
 +C_i(w-i)\sum_{j\in O}\frac{1}{(z-j)(w-j)}.
\]
For an old summation index $j$, subtract the two orders $z,w$ in the sums. Over the common denominator $(z-j)(w-j)$ the numerator is
\[
 (w-z)\bigl(C_i+\eta(i-j)B_{ij}\bigr)=(w-z)C_j.
\]
This also holds at $j=i$. Summing gives $\mathcal C(z)-\mathcal C(w)$, and the remaining three terms in each order give the two $\delta$ terms and $p_z-p_w$ in \eqref{eq:deltaidentity}. Since it vanishes for every old $i$, two distinct old labels first imply that all $\delta_z$ have one value $\lambda$. The remaining constant terms give a common $\xi$, so
\begin{equation}\label{eq:pfun}
 p_z=p(z),\qquad
 p(X)=\lambda X+\xi-\sum_{i\in O}\frac{C_i}{X-i}.
\end{equation}

Define $E_i=(Be)_i$, $\ell_i(X)=\tau_i(w_1+Xw_2)$ and
$P_i=\sum_{w\in N}p_w/(w-i)$. The other mixed repeated-label comparison, using \eqref{eq:oldpzero}, is
\begin{equation}\label{eq:mixedrepeat}
\begin{aligned}
 \frac{z-i}{t}(\Phi_{zz\mid i}-\Phi_{zi\mid z})
 ={}&2e_z+g_z-\sum_{j\in O}\frac{C_j}{(z-j)^2}
        -\sum_{w\in N\setminus\{z\}}\frac{p_w}{z-w}\\
 &+\frac{(z-i)(E_i+\ell_i(z))}{t}-P_i.
\end{aligned}
\end{equation}
Here is the contraction by label. Put $a=z-i$. Remove $a(E_i+\ell_i(z))/t$ from the scaled left side of \eqref{eq:mixedrepeat} and group terms by the summation label. Equation~\eqref{eq:Hmixed} then gives
\[
\begin{array}{c|l}
\text{label}&\text{remaining contribution}\\ \hline
 j\in O,\ j\ne i & -C_j/(z-j)^2\\
 i & e_z-p_z/a-C_i/a^2\\
 w\in N,\ w\ne z & -p_w/(w-i)-p_w/(z-w)\\
 z & e_z .
\end{array}
\]
For the first row, write $c=z-j$. Its numerator over $c^2$ is $\eta B_{ij}(a-c)-C_i=-C_j$. The third row uses $a=(w-i)+(z-w)$. The remaining $\tau_z$ term contributes $g_z$. The terms with denominators $w-i$, including $p_z/a$ from the second row, give $-P_i$. This proves \eqref{eq:mixedrepeat}. The companion checker \supppath{tools/check_reader_identities.py} verifies these contractions symbolically.

All terms in \eqref{eq:mixedrepeat} except the last two are independent of $i$. Hence the quadratics
\[
 (X-i)(E_i+\ell_i(X))-tP_i
\]
have the same values at every added label, and therefore are a single polynomial $Q_0(X)$ of degree at most two. Evaluation at $X=i$ gives $P_i=-Q_0(i)/t$.

For any polynomial $q_0$ of degree at most eight,
\[
 \frac{q_0(X)}{\mathscr D(X)}
   =\sum_{i\in O}\frac{q_0(i)}{\mathscr D'(i)(X-i)}.
\]
Its expansion at infinity is $O(X^{-4})$. Consequently the coefficients $q_0(i)/\mathscr D'(i)$ annihilate the values of every quadratic on $O$, and in particular annihilate the $P_i$. Interchanging the two finite sums then proves the moment identity
\begin{equation}\label{eq:moments}
 \sum_{z\in N}\frac{p(z)q_0(z)}{\mathscr D(z)}=0
 \qquad(\deg q_0\le8).
\end{equation}
The important feature is $\mathscr D(z)>0$ for every added label. The coefficients of $p$ can be complex; positivity will be applied separately to its real and imaginary parts.

\subsection{The seed-specific zero bound}
By \eqref{eq:Cprofile}, each real or imaginary part of $p$ lies in the real rational-function space
\begin{equation}\label{eq:realspace}
 h(X)=\lambda_0X+\xi_0-
       \sum_{i=1}^{12}\frac{b_0+b_1i^2+b_2a_i}{X-i}.
\end{equation}
We now bound its zeros on $X>12$.

\begin{lemma}[Wronskian sign certificate]\label{lem:wronskian}
Every nonzero real function \eqref{eq:realspace} has at most five distinct zeros on $(12,\infty)$.
\end{lemma}
\begin{proof}
Set
\[
 F_0(X)=\sum_i\frac1{(X-i)^3},\quad
 F_1(X)=\sum_i\frac{i^2}{(X-i)^3},\quad
 F_2(X)=\sum_i\frac{a_i}{(X-i)^3}.
\]
Write $r=F_1/F_0$ and $h_2=F_2/F_0$. Here $F_0>0$. The numerator of $r'$ has the sign of
\[
 -3\sum_{i<j}(j^2-i^2)
 \frac{1}{(X-i)^3(X-j)^3}
 \left(\frac1{X-j}-\frac1{X-i}\right),
\]
so $r'<0$. Write the three Wronskian columns as $F_0$ times $1,r,h_2$ and use row operations on their first and second derivatives. This gives
\[
 \Wr(F_0,F_1,F_2)=F_0^3(r'h_2''-r''h_2')
                 =F_0^3(r')^2(h_2'/r')'.
\]
Here $F_0>0$ and $r'<0$, so both divisions are valid on $X>12$.

Define the integer polynomial
\begin{equation}\label{eq:Wpoly}
\begin{aligned}
 \mathcal W(Y)&=\sum_{i<j<k}\omega_{ijk}(j-i)(k-i)(k-j)
       \prod_{h\in O\setminus\{i,j,k\}}(Y+12-h)^5,\\
 \omega_{ijk}&=(j^2-i^2)(a_k-a_i)-(k^2-i^2)(a_j-a_i).
\end{aligned}
\end{equation}
Expansion of the Wronskian over triples of pole functions gives
\begin{equation}\label{eq:Wrformula}
 \Wr(F_0,F_1,F_2)(X)
      =-36\frac{\mathcal W(X-12)}{\mathscr D(X)^5}.
\end{equation}
Indeed, after factoring $(X-i)^{-3}$ from each pole column, its derivative factors are $1$, $-3/(X-i)$, and $12/(X-i)^2$. Their determinant is $-36$ times the Vandermonde in the reciprocal pole gaps. This gives the sign and all denominator powers in \eqref{eq:Wrformula}.

The finite integer certificate expands \eqref{eq:Wpoly}, of degree $45$, and verifies the following complete coefficient sign pattern:
\begin{center}
\begin{tabular}{lll}
\toprule
Powers of $Y$&Number of coefficients&Sign\\
\midrule
$0,\ldots,20$&21&Strictly positive\\
$21,\ldots,45$&25&Strictly negative\\
\bottomrule
\end{tabular}
\end{center}
All forty-six integers and the direct convolution checker are in the companion, at the locations in Appendix~\ref{app:map}. This calculation uses only the twelve printed $a_i$ and integer arithmetic; it is independent of $s,t,d$. Descartes' rule of signs gives at most one positive zero of $\mathcal W$, counting multiplicity.

For a nonzero combination $b_0F_0+b_1F_1+b_2F_2$, divide by $F_0$, differentiate, and divide by the nowhere-zero $r'$. The resulting function is $b_1+b_2h_2'/r'$. If $b_2\ne0$, its derivative has at most one zero, so Rolle's theorem bounds its zeros by two and the zeros of the original combination by three. If $b_2=0$, strict monotonicity of $r$ gives the needed bound directly. The $F_j$ are independent because their Wronskian is not identically zero. The second derivative of \eqref{eq:realspace} is $-2(b_0F_0+b_1F_1+b_2F_2)$. Two further uses of Rolle give at most five zeros for $h$, unless it is affine, when the assertion is immediate.
\end{proof}

Suppose a real or imaginary part of $p$ has a nonzero sample at an added label. In their increasing order, its nonzero samples have at most five sign changes by Lemma~\ref{lem:wronskian}. Choose a real polynomial with one simple root between the successive nonzero samples at each sign change, and choose its overall sign to agree with those samples. Its degree is at most five, hence it may be used as $q_0$ in \eqref{eq:moments}. Taking the corresponding real or imaginary part makes every summand nonnegative and at least one positive, a contradiction. Both parts of $p$ therefore vanish at every added label. There are at least fifteen of those labels, so Lemma~\ref{lem:wronskian} implies $p\equiv0$.

\subsection{Killing the remaining coordinates}
The residues and polynomial part of \eqref{eq:pfun} now give $C_i=0$ and $\lambda=\xi=0$. Not all $b_i$ can agree, since $10B_{1,3}-11B_{1,2}=7$. Equation~\eqref{eq:Cprofile} consequently gives $\eta=0$, and hence
$p_a=\gamma_a=0$ for every label, with $g_z=e_z$ on $N$.
The tensor is now $H_{aab}=e_b$ for $a\ne b$ and zero on distinct triples. For distinct $a,b,c$, the third pairing is $B_{ac}e_b+B_{bc}e_a+B_{ab}g_c$. Subtract the symmetric expression $B_{ac}e_b+B_{bc}e_a+B_{ab}e_c$. The third-slice equations require the remainder $(g_c-e_c)B_{ab}$ to be invariant under permutations of $a,b,c$. With distinct old $i,j$ and an added $z$ this gives $(g_i-e_i)B_{jz}=(g_z-e_z)B_{ij}=0$. Since $B_{jz}=t/(j-z)\ne0$, also $g_i=e_i$ on $O$.

The repeated-label equations reduce to
\begin{equation}\label{eq:remainingtail}
 \tau_k(w_1+iw_2)+(Be)_k=3B_{ik}e_i\qquad(i\ne k).
\end{equation}
Fix an added $k$. At two other added labels the right side is zero, so the affine left side vanishes identically in $i$. Nonzero mixed entries force every old $e_i$ to be zero. Next fix an old $k$ and use two other old $i$; the same argument forces all added $e_i=0$. Thus $e=g=0$, and \eqref{eq:remainingtail} kills $\tau_k(w_1),\tau_k(w_2)$. The normalized kernel is zero. This proves the rank assertion of Theorem~\ref{thm:threshold} for $d\ge27$.

\section{Exact certificates for the finite bridge}\label{sec:finite}
The interpolation proof cannot simply be shortened to one or two added labels: the degree-$13$ polynomial in \eqref{eq:addedrepeat} then has too few known zeros. The following finite identities supply the missing dimensions, without extending a sampled calculation to a universal statement.

\subsection{Dimensions fourteen through seventeen}
\begin{lemma}[Specialization-safe finite reduction]\label{lem:finitereduction}
For $13\le d\le17$, the full framed matrix admits $6d-20$ nonzero rational constant pivots. The residual rows have a ten-dimensional rational coefficient row space. A basis gives a polynomial matrix $M_d(u,v)$ with $10$ rows and $22-d$ columns, and for every pair in \eqref{eq:domain},
\begin{equation}\label{eq:finiterank}
 \rk L_d(s,t)=7d-22+\rk M_d(1/t,s/t).
\end{equation}
The exact certificates account for every original row, including the zero rows.
\end{lemma}
\begin{proof}
Apply the frame \eqref{eq:frame} to all rows of \eqref{eq:rows}, not just to the mixed rows which motivate it. The stored pivot schedules list the row, column, and nonzero rational value of every pivot. Their exact replay yields the following finite data:
\begin{center}
\small
\begin{tabular}{rrrrrr}
\toprule
$d$&Original rows&Frame columns&Pivots&Nonzero residual rows&Size of $M_d$\\
\midrule
13&1820&67&58&165&$10\times9$\\
14&2240&72&64&174&$10\times8$\\
15&2720&77&70&183&$10\times7$\\
16&3264&82&76&192&$10\times6$\\
17&3876&87&82&201&$10\times5$\\
\bottomrule
\end{tabular}
\end{center}
Every residual entry has total degree at most three. Flattening the rows by column and monomial gives coefficient spaces with respectively $30,28,26,24,22$ positions. Constant rational row reduction has rank ten in each case. For $d=13,14$ the companion reconstructs the full coefficient space. For $d=15,16,17$ it gives constant expressions for every residual row in the ten selected rows. The selected rows themselves give the reverse inclusion. The verification report lists the files by dimension. The constant-row principle after \eqref{eq:frameoffset} proves the equality at every specialization. The offset is $(d-2)+(6d-20)=7d-22$.

This is a finite certificate lemma: its inputs are the printed seed, the original row convention, the schedules and coefficient rows in the companion. The verifiers reconstruct the rows from those equations over $\Q[u,v]$, check all pivots, and check coefficientwise row-space equality. No parameter is inverted in this reduction.
\end{proof}

For $14\le d\le17$, selected maximal minors of $M_d$ suffice to exclude every rank defect. Normalize each by a nonzero rational constant to an integer polynomial $D_j(u,v)$; the exact scale is part of its certificate. The following are the actual degree supports, not bounds inferred from a different dimension:
\begin{center}
\small
\begin{tabular}{rllll}
\toprule
$d$&Homogeneous degrees of $D_j$&Multiply by&Degree in $q=t^2$&Minors needed\\
\midrule
14&$6,8,10,12$&$t^{12}$&3&5\\
15&$3,5,7,9,11$&$t^{11}$&4&6\\
16&$2,4,6,8,10$&$t^{10}$&4&6\\
17&$1,3,5,7,9$&$t^9$&4&7\\
\bottomrule
\end{tabular}
\end{center}
Thus $t^{h_d}D_j(1/t,s/t)=\sum_{k=0}^{r_d} C_{jk}(s)q^k$, where $(h_d,r_d)=(12,3),(11,4),(10,4),(9,4)$ in these four cases. Multiplication by $t^{h_d}$ is a unit on the target domain; there is no choice of square root and no exclusion of $s=0$.

\begin{lemma}[Finite coefficient-determinant certificates]\label{lem:bezoutbridge}
For each $14\le d\le17$, coefficient determinants $H_j(s)$ formed from the above rows satisfy an exact identity
\begin{equation}\label{eq:bridgebezout}
 \sum_j U_j(s)H_j(s)=1\quad\text{in }\Q[s].
\end{equation}
The degrees and certificate sizes are
\begin{center}
\begin{tabular}{rrrr}
\toprule
$d$&Number of $H_j$&Degrees of $H_j$&Degrees of $U_j$\\
\midrule
14&2&$36,36$&$35,35$\\
15&2&$35,35$&$34,34$\\
16&2&$30,30$&$29,29$\\
17&3&$25,25,25$&$33,33,14$\\
\bottomrule
\end{tabular}
\end{center}
It follows that $\rk L_d=6d$ on \eqref{eq:domain} in all four dimensions.
\end{lemma}
\begin{proof}
Maximal-minor slots are indexed from zero in lexicographic order among row subsets of the ten-row matrix. The required slots are
\[
\begin{array}{c|l}
14&2,4,5,7,8\\
15&3,6,8,9,12,14\\
16&4,8,11,13,14,18\\
17&5,10,14,17,19,20,25.
\end{array}
\]
In dimension $14$, take coefficient determinants on the first four listed rows, then on the first three and the fifth. In dimensions $15$ and $16$, take the first five, then the first four and the sixth. In dimension $17$, use the first four rows together with, in turn, the fifth, sixth, and seventh. These prescriptions specify each $H_j$ without a search. The stored exact coefficient arrays for $U_j$ verify \eqref{eq:bridgebezout} by polynomial multiplication. Independent checks reconstruct the determinants by integer evaluation on degree-covering grids or by signed-subset expansion and clear all constant denominators before checking the final integer identity.

If a rank defect occurred, every selected minor would vanish. Each coefficient matrix would kill the nonzero vector $(1,q,\ldots,q^{r_d})^{\mathsf T}$, so every $H_j(s)$ would vanish, contradicting \eqref{eq:bridgebezout}. Lemma~\ref{lem:finitereduction} gives full original rank. In dimension $17$ the first two $H_j$ have a common factor of degree $15$; the third determinant is essential to this certificate. It cannot be omitted by analogy with the preceding dimensions.
\end{proof}

The dimension-$15$ and $16$ proof uses the indicated six genuine minors, not an assertion that every maximal-minor slot was enumerated. The dimension-$17$ audit additionally checks all $252$ slots, of which $126$ vanish identically. These are exact characteristic-zero coverage arguments. A rank-deficient point on the excluded chart boundary $u=0$ cannot invalidate them, since \eqref{eq:chart} identifies the assigned domain precisely with $u\ne0$.

\subsection{Dimensions eighteen through twenty-one}
In this range $5d-3$ constant rational pivots in the common $5d+2$ frame leave
\begin{equation}\label{eq:ycoordinates}
 y=(\sigma'_d(w_1),\sigma'_d(w_2),\tau'_d(w_3),\rho,\nu)^{\mathsf T}.
\end{equation}
Let $R_{i,j}$ be the residual of $\Phi'_{ij\mid j}-\Phi'_{jj\mid i}$ and $S_{i,j}$ the residual of $\Phi'_{ii\mid j}-\Phi'_{ij\mid i}$ after these pivots, for $i<j$. To make the rule concrete, before elimination the repeated-label row $R_{i,j}$ is
\begin{equation}\label{eq:repeatrow}
\begin{aligned}
 \sum_{\ell=1}^{d} B'_{j\ell}H_{ij\ell}
 -\sum_{\ell=1}^{d} B'_{i\ell}H_{jj\ell}
 +B'_{ij}\tau'_j(w_3)
 -\tau'_i(w_1+jw_2+B'_{jj}w_3).
\end{aligned}
\end{equation}
Thus it is a row of the full operator, not of a smaller core contraction. If the sorted triple has zero-based lexicographic index $k$, $R_{i,j}$ is original row $4k+3$ and $S_{i,j}$ is row $4k+1$.

\begin{lemma}[Four-dimension repeated-row identity]\label{lem:gap}
For $18\le d\le21$, form $C_d(u,v)$ by the following row rule, in the displayed order and with $j$ increasing:
\begin{center}
\begin{tabular}{ll}
\toprule
Residual row&Labels\\
\midrule
$R_{1,j}$&$4\le j\le12$\\
$R_{1,j}$&$17\le j\le d$\\
$S_{3,j}$&$17\le j\le d-1$\\
$R_{3,j}$&$17\le j\le d-1$\\
\bottomrule
\end{tabular}
\end{center}
It has $3d-41$ rows and five columns. The companion supplies matrices $Y_d$ with entries in the rational span of $1,u^2,uv,v^2$ such that
\begin{equation}\label{eq:gapidentity}
 Y_d(u,v)C_d(u,v)=\diag(1,1,1,1,u)
                  \quad\text{in }\Q[u,v]^{5\times5}.
\end{equation}
Consequently $\rk L_d=6d$ for all pairs in \eqref{eq:domain}.
\end{lemma}
\begin{proof}
The exact certificate contains the original row indices, all constant pivots, and every nonzero multiplier coefficient. The four cases are
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$d$&Original rows&Constant pivots&Rows of $C_d$&Original rank\\
\midrule
18&4560&87&13&108\\
19&5320&92&16&114\\
20&6160&97&19&120\\
21&7084&102&22&126\\
\bottomrule
\end{tabular}
\end{center}
Here is why the verification of the polynomial identity is finite and specialization-safe. Before the frame, $H$ uses the primed slice at most once and the third pairing uses it at most once again. Frame substitution adds at most one degree. Every framed original entry therefore has total degree at most three in $u,v$. The ten points $(1+i,j)$ for $i,j\ge0$, $i+j\le3$, determine it uniquely; inversion of their evaluation matrix is rational. The verifier reconstructs the selected original rows on this grid, checks an eleventh rational point, replays the constant pivots in $\Q[u,v]$, and multiplies out all $25$ entries of \eqref{eq:gapidentity} for each dimension. The pivot rows and selected residual rows number $87+13$, $92+16$, $97+19$ and $102+22$ in increasing dimension, giving $448$ original third-slice rows in total. A separate comparison in the original $(s,t)$ coordinates checks every row at $(0,1),(1,1),(2,1),(0,2),(1,2),(0,3)$. Evaluation on $1,s,t,s^2,st,t^2$ at these points has determinant $-4$, so the six values determine each degree-two coefficient array. The companion records this check in \supppath{verification/R01-receiving/threshold-binding.json}.

The multipliers were found by selecting coefficient columns modulo $65{,}537$, then solving the selected rational square systems and multiplying back on every coefficient column. The resulting rational identities, not the modular selection, are the proof. A kernel vector satisfies $C_dy=0$. Since $u\ne0$, \eqref{eq:gapidentity} gives $y=0$. Back substitution kills every frame coordinate, and its injectivity kills the original vector.
\end{proof}

\subsection{Dimensions twenty-two through twenty-six}
A different row selection works in these five dimensions. It can be understood as handling the old directions that the added-label moments have not yet killed. If $m=|N|$ and $D_i^*=\prod_{z\in N}(z-i)$, divided differences of \eqref{eq:addedrepeat}, with up to $m-4$ added nodes omitted, give
\begin{equation}\label{eq:finiteMoments}
 \sum_{i=1}^{12}\frac{i^j p_i}{D_i^*}=0,
             \qquad0\le j\le m-4.
\end{equation}
Indeed the divided difference of $1/(X-i)$ at nodes $Z$ is
$(-1)^{|Z|-1}/\prod_{z\in Z}(z-i)$; order at least two kills the affine side of \eqref{eq:addedrepeat}. Successive omitted-node sets give polynomials of consecutive degrees, hence all monomials in \eqref{eq:finiteMoments}. The scaled Vandermonde matrix has rank $m-3$, leaving $15-m=27-d$ old $p_i$ directions. This observation motivates, but does not replace, the following complete certificate.

\begin{lemma}[Nineteen-row identity]\label{lem:nineteen}
For $22\le d\le26$, $5d-3$ nonzero rational constant pivots leave \eqref{eq:ycoordinates}. Let $C_d$ have the nineteen rows
\[
\begin{array}{c|l}
R_{1,j}&j=4,5,\ldots,12\\
R_{1,j}&j=17,18,19,20,21,d\\
R_{3,j}&j=17,18,19,20.
\end{array}
\]
There is a constant rational $5\times19$ matrix $Y_d$ satisfying
$Y_dC_d=\diag(1,1,1,1,u)$. Hence $L_d$ has rank $6d$ on \eqref{eq:domain}.
\end{lemma}
\begin{proof}
The nineteen coefficient vectors and the five rows of weights are supplied in the nested uniform-rank certificate. The verifier reconstructs the original rows using the same total-degree-three interpolation bound as in Lemma~\ref{lem:gap}, checks each constant pivot, and multiplies out all $25$ entries of the identity. In dimensions $22,23,24,25,26$ the pivot counts are $107,112,117,122,127$, respectively. All nineteen row labels exist and are distinct in each dimension. Multiplication by $Y_d$, invertibility of $u$, and back substitution give a zero kernel exactly as before. These constant multipliers differ from the degree-two multipliers needed in dimensions $18$--$21$.
\end{proof}

Lemmas~\ref{lem:bezoutbridge}, \ref{lem:gap}, and~\ref{lem:nineteen}, together with Section~\ref{sec:tail}, cover every $d\ge14$. Proposition~\ref{prop:tangent} proves the nonsmoothability assertion of Theorem~\ref{thm:threshold}. Each finite range has its own proof and uses the full contraction in its own dimension.

\section{The complete exceptional locus in dimension thirteen}\label{sec:thirteen}
A rank defect is necessary for a smoothing here, but is not sufficient by itself. We first determine every defect, including its exact rank; Section~\ref{sec:smoothing} then constructs the required deformations. No numerical root search is used.

\subsection{Elimination in the squared coupling}
In dimension $13$, Lemma~\ref{lem:finitereduction} gives
\begin{equation}\label{eq:rank13}
 \rk L_{13}=69+\rk M_{13},\qquad M_{13}\in\operatorname{Mat}_{10\times9}(\Q[u,v]).
\end{equation}
The nine remaining coordinates are
\[
 \sigma'_{12}(w_2),\ \tau'_{12}(w_3),\
 \sigma'_{13}(w_1),\ \sigma'_{13}(w_2),\
 \tau'_{13}(w_1),\ \tau'_{13}(w_2),\ \tau'_{13}(w_3),\ \rho,\ \nu.
\]
Let $D_i(u,v)$, for $0\le i\le9$, be the primitive integer representative of the determinant obtained by deleting row $i$. Multiplication of an individual determinant by a nonzero rational number is immaterial. Its only homogeneous degrees are $13,11,9$. Writing $q=t^2$ and substituting $(u,v)=(1/t,s/t)$ therefore gives
\begin{equation}\label{eq:quad13}
 t^{13}D_i(1/t,s/t)=C_{i0}(s)+C_{i1}(s)q+C_{i2}(s)q^2.
\end{equation}
There is no loss at $t\ne0$. Write $C=(C_{ij})_{0\le i\le9,\,0\le j\le2}$.

\begin{lemma}[Exact elimination certificate]\label{lem:elimination}
The following identities hold over $\Q[s]$ for the specified matrix $M_{13}$.
\begin{enumerate}
\item The monic greatest common divisor of the $120$ three-row determinants of $C$ is a degree-$25$ polynomial $G$. There is an exact B\'ezout identity expressing $G$ in their ideal. In lexicographic order of the increasing row triples, the first two nonzero determinants already have greatest common divisor $G$; each has degree $33$.
\item Put $(N_0,N_1,N_2)=C_0\times C_1$, where $C_0,C_1$ are the first two rows. Then
\[
 \gcd(G,N_0)=\gcd(G,N_1)=1,\qquad
 G\mid N_0N_2-N_1^2,
\]
and, for every $i$,
\[
 G\mid C_{i0}N_0^2+C_{i1}N_0N_1+C_{i2}N_1^2.
\]
\item The primitive integer polynomial $P$ proportional to $G$, with positive leading coefficient, is irreducible modulo $65{,}551$ and has degree $25$ there.
\end{enumerate}
\end{lemma}
\begin{proof}
These are finite polynomial identities. The companion contains the ten actual quadratic coefficient rows, all determinant prescriptions, the exact gcd and B\'ezout certificates, and their checking programs. Determinants are computed from the displayed residual matrix, not inferred from sampled roots. The full elimination checker sums the stored B\'ezout multiples of all $120$ determinants to $G$. The lightweight checker verifies divisibility of every determinant by $P$ and recovers $P$ as the primitive gcd of the first two nonzero determinants. For irreducibility the finite-field check is the degree-$25$ criterion
\[
 X^{65551^{25}}\equiv X\pmod{\overline P},\qquad
 \gcd\bigl(\overline P,X^{65551^5}-X\bigr)=1.
\]
The prime divisors of $25$ consist only of $5$, so these two tests suffice. The leading coefficient remains nonzero, and Gauss's lemma gives irreducibility of $P$ over $\Q$. The replay records distinguish this exact finite certificate from the written reduction identifying $M_{13}$ with the original tangent problem.
\end{proof}

If the original rank is deficient, \eqref{eq:quad13} says that $C(s)$ kills $(1,q,q^2)^T$. Its three-row determinants vanish, so the B\'ezout identity forces $G(s)=0$. Conversely, at a root of $G$, $N_0$ is nonzero. The first two rows are independent, and their kernel is spanned by $(N_0,N_1,N_2)$. Its first coordinate forces
\begin{equation}\label{eq:qratio}
 q=N_1(s)/N_0(s).
\end{equation}
The cross-product identity makes the third coordinate equal to $q^2$, and the remaining identities make all ten equations hold. This proves both necessity and sufficiency, not just a projection of the exceptional locus onto the $s$-line.

For compact integral coordinates, normalize the pair $(N_1,N_0)$ by a common rational factor so that its combined integer coefficient list is primitive and the second polynomial has positive leading coefficient. The result is $(A,D)$, with
\[
 \deg P=25,\qquad \deg A=22,\qquad \deg D=20.
\]
Thus the exceptional set is exactly
\begin{equation}\label{eq:exceptional}
 \mathcal E_{13}=\{(s,t)\in\C\times\C^\times:
                       P(s)=0,\ D(s)t^2=A(s)\}.
\end{equation}
Appendix~\ref{app:coordinates} specifies these polynomials without a root-ordering convention and locates every coefficient. In the frozen coefficient normalization,
$A=-N_1/81944944246$ and $D=-N_0/81944944246$.
Irreducibility in characteristic zero makes the $25$ roots distinct. The coprimality identities make $A$ and $D$ nonzero at each root. Consequently each root gives two distinct nonzero values of $t$, and $|\mathcal E_{13}|=50$. This counts parameter pairs. In particular the two opposite coupling signs are isomorphic by changing the signs of all added generators; no assertion of $50$ different isomorphism classes is intended.

\subsection{Exact rank at every exceptional pair}
It remains possible in an elimination argument that different exceptional points have different nullities. Here a second certificate rules that out. Work in the field
\begin{equation}\label{eq:KE}
 K=\Q[s]/(G),\qquad q=A/D\in K^\times,
 \qquad E=K[t]/(t^2-q).
\end{equation}
In fact $E$ is a field. Evaluate the primitive integer polynomial $P$ and the integer coordinates of $q$ at $8$:
\[
 \bigl(P(8),P'(8),A(8),D(8)\bigr)\equiv(0,9,16,2)\pmod {19}.
\]
By Hensel's lemma the simple root $8$ lifts to a root $\alpha\in\mathbb Z_{19}$. Irreducibility of $P$ gives an embedding $K\hookrightarrow\mathbb Q_{19}$ sending $s$ to $\alpha$. The denominator is a unit there, so the image of $q$ is a unit with residue $16/2=8$. Since $8^9\equiv-1\pmod {19}$, this residue is a nonsquare. A square unit in $\mathbb Q_{19}$ has square residue. Thus $q$ is a nonsquare in $K$, and $[E:\Q]=2[K:\Q]=50$. The $50$ exceptional pairs are precisely its complex embeddings.

Multiply the nine columns of $M_{13}(1/t,s/t)$ by the powers of $t$ with exponents
\begin{equation}\label{eq:columnweights}
 (1,1,2,2,1,1,2,2,3).
\end{equation}
Every monomial in a column becomes $s^b q^{(w-a-b)/2}$, where $u^av^b$ was the original monomial and $w$ is that column's exponent; the certificate checks $w-a-b\ge0$ and even for every nonzero monomial. This produces a matrix over $K$. Eight pivots have inverses certified by Euclidean identities modulo $G$. The saved pivots and the monomial check are in \supppath{A084/reduction_audit/residual_kernel.json} and \supppath{verify_saved_kernel.py} in that directory. The inverses remain valid under every complex embedding of $K$, so the residual rank is at least eight at all $25$ roots, for either sign of $t$.

For the other inequality, the companion gives an explicit vector in all $78$ original normalized coordinates. Each entry is represented as $a(s)+t b(s)$, with $a,b\in\Q[s]$ of degree less than $25$. Substitution into every one of the $1820$ original rows gives zero in $E$. Its coordinate
\begin{equation}\label{eq:kernelunit}
 \sigma_{13}(w_3)=q
\end{equation}
is a unit, so the vector is nonzero at every specialization. Together with \eqref{eq:rank13} this proves
\[
 \rk L_{13}=69+8=77\quad\text{on }\mathcal E_{13}.
\]
Off $\mathcal E_{13}$, at least one maximal minor is nonzero, so the rank is $78$. Proposition~\ref{prop:tangent} already makes every point of the complement nonsmoothable. The remaining issue is genuinely geometric: does the one-dimensional normalized tangent at each exceptional point integrate to a reduced algebra?

\section{An actual smoothing at every exceptional pair}\label{sec:smoothing}
We now answer that question by one polynomial multiplication law over $E[\eps]$. The construction has two logically separate parts. Exact associativity makes it a finite free family. A trace determinant then proves that its nonzero fibres are reduced. Neither a tangent vector nor a finite-order deformation alone would give the conclusion.

\subsection{The coefficient algebra and the complete cochains}
On the free rank-$17$ module with basis
\[
 1,x_1,\ldots,x_{13},w_1,w_2,w_3
\]
and basis degrees $0,1,\ldots,1,2,2,2$, construct
\begin{equation}\label{eq:smoothlaw}
 \mu_\eps=\mu+\eps f_1+\eps^2f_2+\eps^3f_3+\eps^4f_4.
\end{equation}
The unit is fixed. Each $f_r$ is symmetric and lowers the sum of input degrees by $r$. These degree constraints list every possible nonzero slot; there is no omitted higher binary cochain.

The full kernel from \eqref{eq:kernelunit} supplies the raw first cochain through \eqref{eq:H} and the $VW$ values $(0,\sigma,\tau)$. Write its $VV$ part as $h$ and its $VW$ part as $F_x(w)$. Subtract the compensated translation with coordinates
\[
 a_i=\frac{1}{17}\Tr(M_{x_i})^{(1)}.
\]
Here the superscript denotes the coefficient at first order. The resulting $f_1$ has all $13$ first-order multiplication traces zero. This removes a translation; it neither removes the nontranslation class nor alters the zero first component of $F_x$.

At order two the complete allowed slots are
\begin{equation}\label{eq:f2}
 f_2(x,y)=a(x,y)1,\quad f_2(x,w)=Q_wx,\quad
 f_2(w,w')=C(w,w').
\end{equation}
There are $91+507+18=616$ coefficients after input symmetry, before associativity and gauge conditions. The three homogeneous gauge directions change each $Q_w$ by a scalar matrix, as in Lemma~\ref{lem:higher}. Fix them by
\begin{equation}\label{eq:gaugeQ}
 (Q_w)_{13,13}=0\quad(w=w_1,w_2,w_3).
\end{equation}
For the pairing $(xy)w-(yw)x$, define the known forcing
\[
 O(x,y,w)=F_{h(x,y)}(w)-F_xF_y(w).
\]
Antisymmetrizing the $VVW$ equations first makes $Q_w$ symmetric and then uses the simple diagonal slice to give
\begin{equation}\label{eq:forceQ}
 (Q_w)_{ij}=\frac{(F_jF_i-F_iF_j)(w)_{w_2}}{i-j}
              \quad(i\ne j).
\end{equation}
The third-slice equations on the star edges $(i,13)$ determine its diagonal entries from \eqref{eq:gaugeQ}. The parameter-dependent divisions are only by $B_{i,13}=t/(i-13)$, which is a unit in $E$. In exact arithmetic $t^{-1}=t/q$, and the inverse of $q$ is checked in $K$.

Set $Z(x,y,w)=\mu(x,Q_wy)-O(x,y,w)$. Interpolate this in the $\mu(x,y)$ input on the three marks, obtaining $\widetilde Z(u,w)$ for $u\in W$. Its skew part forces the functional
\[
 \overline a(e_r)=\widetilde Z(e_r,e_s)_{e_s}
                    -\widetilde Z(e_s,e_r)_{e_s},\qquad s\ne r,
\]
where $e_1,e_2,e_3$ denotes the basis of $W$. Then
\[
 C(u,w)=\widetilde Z(u,w)-\overline a(u)w,
\qquad
 a(x,y)=\bigl(Z(x,y,w_1)-C(\mu(x,y),w_1)\bigr)_{w_1}.
\]
The duplicate choices and symmetry of $C$ are checked, not assumed. These formulas construct a candidate; all the unused equations are tested below.

For clarity, the same interpolation used throughout the forcing has a fixed, parameter-independent formula. If a linear map $T$ on $W$ is to take values $R_{ij}$ on $\mu_{ij}$, the marks give
\begin{equation}\label{eq:markinterpolation}
\begin{aligned}
 T(w_3)&=(10R_{13}-11R_{12})/7,\\
 T(w_2)&=R_{22}-R_{11}-16T(w_3),\\
 T(w_1)&=R_{11}-T(w_2)+12T(w_3).
\end{aligned}
\end{equation}
This uses their determinant $7$, not an old edge that could vanish at some $s$.

There are precisely $117$ third-order slots: $f_3(x,w)=b(x,w)1$ and $f_3(w,w')=T(w,w')\in V$. At order four there are precisely six symmetric $WW\to\C1$ slots. With lower orders already known, put
\[
 O_r(i,j,w)=\sum_{\substack{a+b=r\\a,b>0}}
 \bigl(f_b(f_a(x_i,x_j),w)-f_b(f_a(x_i,w),x_j)\bigr).
\]
The third-order equation is
\[
 T(\mu_{ij},w)-b(x_i,w)x_j+O_3(i,j,w)=0.
\]
Hence
\[
 b(x_i,w)=\bigl(O_3(i,j,w)-O_3(j,i,w)\bigr)_j
\]
with $j=13$ for $i<13$ and $j=1$ for $i=13$. Equation \eqref{eq:markinterpolation} then forces $T$. At order four it forces the scalar values from
$f_4(\mu_{ij},w)=-O_4(i,j,w)$. The construction checks repeated determinations for equality. Thus \eqref{eq:smoothlaw}, together with the kernel coordinates and these finite operations in $E$, is an explicit representation of every multiplication coefficient, even though its fully expanded rational coefficient list is lengthy.

\subsection{Full associativity, not only a jet}
\begin{lemma}[Associative polynomial law]\label{lem:associative}
The cochains just constructed are unital, symmetric and of the stated degrees. The law \eqref{eq:smoothlaw} is associative over $E[\eps]$.
\end{lemma}
\begin{proof}
The exact certificate enumerates every sorted triple of the $16$ nonunit basis vectors, including repeated indices, and compares both alternative pairings with the first. At order $r$ it checks every output coordinate of degree equal to the input-degree sum minus $r$. For example, at order one only triples of generators in $V$ contribute. Each of the $\binom{15}{3}=455$ sorted triples gives two comparisons in the three coordinates of $W$, hence $2\cdot455\cdot3=2{,}730$ equations. The numbers of scalar equations in $E$ at all six orders are
\begin{center}
\begin{tabular}{r|rrrrrr|r}
Order&1&2&3&4&5&6&Total\\\hline
Equations&2730&13468&8476&2634&416&20&27744
\end{tabular}
\end{center}
Every equation has zero remainder on reducing by $G$ and $t^2-q$. These are exact rational polynomial operations, not floating-point estimates or checks at a generic parameter. Unit triples hold because the unit is fixed. The base law is associative since its nonunit products land in its annihilator. Above order six the output degree is negative, so every term is zero. This covers the whole associator of \eqref{eq:smoothlaw}.
\end{proof}

This gives a finite free family of algebras, not merely a formal deformation. It also gives a family in the marked embedded chart. Indeed the words $x_1^2,x_2^2,10x_1x_3-11x_1x_2$ retain their original $W$ components. The other terms have the form $\eps V+\eps^2\C1$. Their change-of-basis matrix, together with $1,x_1,\ldots,x_{13}$, is block triangular of constant determinant $7$. They form a basis for every $\eps$, and the $x_i$ generate throughout. The special fibre is exactly \eqref{eq:law} at the chosen exceptional pair.

\subsection{A nonzero trace determinant in characteristic zero}
For a finite free algebra let its trace pairing be $(a,b)\mapsto\Tr(M_{ab})$, and let $\Delta(t,\eps)$ be its determinant in the displayed basis. Over a field this pairing is nondegenerate precisely when the algebra is \'etale. A finite \'etale algebra is a product of finite separable fields, so over an algebraic closure it becomes a product of copies of that closure. Conversely, a finite reduced algebra over an algebraically closed field has this product form. Trace commutes with base change, giving the criterion for geometrically reduced fibres used here \cite[Lemmas 49.3.1 and 10.143.4]{Stacks}.

The certificate uses the specialization
\begin{equation}\label{eq:tracepoint}
 p=1039,\qquad s=1024,\qquad t=985,\qquad q=838,
                         \qquad\eps=1.
\end{equation}
The defining relations hold modulo $p$. The trace matrix has rank $17$ and determinant
\begin{equation}\label{eq:trace112}
 \overline\Delta=112\pmod{1039}.
\end{equation}
A specialization is useful only when its arithmetic is legitimate. The good-reduction audit checks all $50{,}124$ rational coefficients in the polynomial representatives of the exact law, and the further $51$ coefficients defining $G$ and $q$: $50{,}175$ denominators in total, all units modulo $1039$. Thus there is a localization $R$ of $\Z$, mapping to $\mathbb F_{1039}$, containing these rational coefficients. The monic quotient
\[
 E_R=R[s,t]/(G(s),\ t^2-q(s))
\]
is free of rank $50$ over $R$ and injects into $E$ after extending scalars to $\Q$. The exact law and its trace lie in $E_R$. If the characteristic-zero trace element were zero, its integral representative would be zero, and could not specialize to \eqref{eq:trace112}. Therefore $\Delta(t,1)$ is nonzero in $E$. This argument uses a torsion-free model of the fixed finite coefficient algebra; it is not a general inference from a favourable reduction of an affine determinantal locus.

The degree convention also makes the dependence on $\eps$ transparent. For invertible $\eps$, the map multiplying a degree-$j$ basis element by $\eps^j$ identifies $\mu_\eps$ with $\mu_1$. Since the sum of the $17$ basis degrees is $13+6=19$, the trace determinants satisfy the polynomial identity
\begin{equation}\label{eq:tracehomogeneous}
 \Delta(t,\eps)=\eps^{38}\Delta(t,1).
\end{equation}
Since $E$ is a field, its nonzero trace determinant survives under each of the $50$ complex embeddings. Equation~\eqref{eq:tracehomogeneous} therefore gives reduced fibres at every $\eps\ne0$ for every exceptional pair. The finite free embedded law therefore smooths the algebra at each of the $50$ parameter pairs. This completes Theorem~\ref{thm:thirteen} and proves sharpness in Theorem~\ref{thm:threshold}.

\subsection{Covariance at the two coupling signs}
The field argument already covers both signs. We now show that the normalized laws themselves are related by an explicit coordinate and parameter change.
Let $\iota$ be the involution of $E$ fixing $K$ and sending $t$ to $-t$. Let $J$ fix the unit, $W$, and the old generators, and send $x_{13}$ to $-x_{13}$. For a bilinear law use $(J\cdot f)(a,b)=J^{-1}f(Ja,Jb)$. The base law satisfies $\mu(-t)=J\cdot\mu(t)$.

\begin{lemma}[Trace descends to the degree-twenty-five field]\label{lem:tracefield}
The constructed law satisfies
\begin{equation}\label{eq:signlaw}
 \mu_{-t,\eps}=J\cdot\mu_{t,-\eps}.
\end{equation}
Consequently $\Delta(t,1)\in K^\times\subset E^\times$.
\end{lemma}
\begin{proof}
The normalized kernel has dimension one over $E$. Its selected coordinate is the unit \eqref{eq:kernelunit}. Applying $J$ changes that coordinate to $-q$, so uniqueness with the chosen normalization gives
$f_1^{\mathrm{raw}}(-t)=-J\cdot f_1^{\mathrm{raw}}(t)$.
Trace centering is equivariant; its translation vector changes by $a(-t)=-Ja(t)$. Thus the same identity holds for the centered $f_1$.

At order two, the difference of two solutions is a homogeneous weight-minus-two cochain. Lemma~\ref{lem:higher}'s unmarked calculation leaves only the three scalar gauge directions; \eqref{eq:gaugeQ} kills them. This gauge is invariant under $J$ because its input and output index $13$ receive two signs. The quadratic forcing therefore gives $f_2(-t)=J\cdot f_2(t)$. The homogeneous weight-minus-three and minus-four kernels vanish. Induction on the forcing gives $f_r(-t)=(-1)^rJ\cdot f_r(t)$ for $r=3,4$, proving \eqref{eq:signlaw}.

A basis change by $J$ multiplies a trace-pairing determinant by $\det(J)^2=1$. Equations \eqref{eq:signlaw} and \eqref{eq:tracehomogeneous}, with even exponent $38$, give
\[
 \Delta(-t,1)=\Delta(t,-1)=\Delta(t,1).
\]
The fixed subalgebra of $\iota$ is $K$: an element $a+tb$ is fixed exactly when $2tb=0$, and both $2$ and $t$ are units. Hence the trace lies in $K$. The preceding good-reduction argument proves that it is nonzero. As $K$ is a field, it is a unit in $K$ and therefore in $E$.
\end{proof}

This also gives a second transfer of the nonzero trace value: a nonzero element of $K$ stays nonzero at both extensions of every embedding of $K$. Equation~\eqref{eq:signlaw} identifies the multiplications themselves at opposite signs.

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\subsection{Scope and further extensions}
The conclusions concern the stated twelve-label seed, the consecutive added labels, and the independent parameter domain $\C\times\C^\times$. They do not classify arbitrary algebras with Hilbert function $(1,d,3)$, assert a universal threshold in embedding dimension, or analyze $t=0$. The exceptional equations classify complex parameter points; no claim is made here about the scheme structure of the determinantal exceptional locus or about the number of isomorphism classes represented by those points. The common coupling and the sign control for this seed are used essentially.

Natural subsequent questions include the geometry of the boundary $t=0$, criteria on other core profiles that ensure the Wronskian sign bound, and the local structure of the Hilbert scheme at the $50$ exceptional parameter points. None is needed to complete the present classification. In particular, a new seed search or a higher-order deformation campaign would be a different project.

\subsection{Research standard and claim status}
The author uses his own published \emph{AI Assisted Mathematical Research Public Release Standard} (AIM-R), version 2.6, editorial edition 2, dated 31 October 2026 \cite{AIMR}, together with his readability guide \cite{Readability}. These are the author's protocols, not an external certification of this article. The companion records the evidence for each claim and the editions examined.

The two theorems remain provisional. Their support combines written proofs, rational and finite-field certificates, and a characteristic-zero construction. The Claude sessions that reviewed the mathematics in R02 and the exposition in R03 each ran the full supplied smoothing calculation. Codex repeated the calculation and separately verified associativity of the constructed law using a cyclic multiplication operator. All $27{,}744$ associativity equations had zero residual. At the good reduction all $50{,}175$ denominator checks passed. The written tangent-space identification, the unbounded-dimensional proof and the geometric transfer have no formal verification. The companion report identifies the trusted operator and arithmetic implementations and the independent comparisons made against them.

The companion file \supppath{Verification_and_Reproducibility_Report.md} maps claims P02.1--P02.4 to their proof premises, finite certificates and execution records. Appendix~\ref{app:map} gives the corresponding sections of the paper. The report distinguishes the original computations, the checks performed during drafting, and the later receiving and editorial checks.

\subsection{Assistance and actual examination}
Robert Barritz directed the project and retains responsibility for the paper. GPT contributed to the mathematics and computation and drafted the first manuscript. Codex checked the calculation and revised the text. Claude (Anthropic) provided adversarial review of both classification proofs and identified the degree-$50$ field structure. The mod-$19$ proof grew out of checking that observation. Two fresh Claude sessions from the same model family examined the exposition. The R03 reader reconstructed representative deductions and compared its operator with the certificate. The R04 reader checked the revised tangent equations and mixed contractions, reconstructed the argument for all $50$ smoothings, and used the earlier receipts for the full characteristic-zero calculation. GPT-6.2 Astra, an internal AI reader with project context, examined the finite certificates for $d=18$--$21$.

GPT-6 Astra Pro examined both proofs in a fresh review of R05. It independently reconstructed the rank operators and checked the minor identities in dimensions $13$ and $14$, examined the proof for arbitrary dimension, and reproduced the finite-field trace. It reviewed the smoothing construction and relied on the supplied records for the full characteristic-zero computation.

The project records document no specialist human mathematical examination of the integrated paper. The companion records the editions examined and the scope of each review.

\subsection{Tools, reproducibility, and sources}
The companion supplies editable \LaTeX, the integer coordinates, the sealed certificate archives, execution receipts and replay instructions. The coordinate check needs only Python. The extended check uses Node.js for the independent finite-field reconstruction. The full dimension-$13$ replay uses \texttt{python-flint}~0.9.0 and NumPy~2.3.5. The receiving check ran all eight stages on Windows. Its receipt identifies the exact source, run time and arithmetic results.

The material external results were checked at the cited versions: the $\kappa$ obstruction and smoothing examples in \cite{EV}, the length-eight comparison in \cite{CEVV}, the forward trivial-negative-tangents implication in \cite{Jel}, and the trace criterion in \cite{Stacks}. The related P01 manuscript \cite{P01} is distinguished from these published inputs and from the present result. Its supplied PDF carries 15 November 2026, while supplied release metadata records 16 November; its citation here is to version 1, not to a silently reconciled date. The companion records the literature checks of 19 and 20 November, including searches of both aiXiv sites. Their scope is limited to the queries and sources listed there.

\subsection{Reuse and corrections}
Original article text and original supporting material are offered under CC0 1.0 Universal. Third-party works, software, and quoted or reproduced source material retain their applicable rights and attribution. The support's license notice explains this boundary; it is not a blanket relicensing of dependencies or cited papers.

Corrections may be submitted through the public form
\url{https://tally.so/r/XxVr7O}. Please identify Version 1 dated 20 November 2026 and the affected statement, equation, or support path.

\appendix
\section{Exact coordinates and certificate conventions}\label{app:coordinates}
The file \supppath{mathematics/dimension-13-coordinates.json} contains every coefficient of $P,A,D$ as decimal integer strings. Its \texttt{variable} is \texttt{s}; \texttt{coefficient\_order} is \texttt{ascending}. Thus the first entry is the constant coefficient. The lengths of the three arrays are $26,23,21$. A human-readable tab-separated transcription is supplied as \supppath{mathematics/dimension-13-coefficients.tsv}. The normalization is as specified after Lemma~\ref{lem:elimination}: $P$ is primitive with positive leading coefficient, and the joint coefficients of $A,D$ are primitive with the leading coefficient of $D$ positive. The SHA-256 of the JSON file is
\begin{center}\small\ttfamily
05c615bd5b4e0a8b372cc654ecb3f1eccadf5159b324150b675cf408a502d4a1.
\end{center}
The file identity is an integrity aid; the mathematical definition is the determinant and primitive-normalization prescription in Section~\ref{sec:thirteen}, with the actual coefficients supplied for use without repeating the elimination. No choice of a numerical complex root is part of the data.

The coefficient ring convention for the kernel and smoothing is $E=K\oplus tK$, $K=\Q[s]/(G)$, using reduced representatives of degree less than $25$. A pair $(a,b)$ means $a+tb$, and multiplication uses $t^2=q=A/D$. The original dimension-$13$ archive contains \supppath{reduction_audit/full_kernel_vector.json}, the exact forcing code, and the associativity constructor. A separate root-level replay extracts the archives to a disposable directory and checks their hashes before using them. Existing frozen files are not patched in place.

For every operator certificate, rows use sorted triples in lexicographic order and the four-row order of \eqref{eq:rows}; zero rows retain their positions. Original contractions sum through the actual dimension $d$. The $d=18$--$21$ and $d=22$--$26$ certificates use the primed chart and frame of Section~\ref{sec:frame}. Determinant slots in the lower-dimensional certificates are zero-based; the companion preserves their explicit row lists. A multiplier identity is interpreted in its stated polynomial ring before any specialization.

\section{Reader's map to the evidence}\label{app:map}
The following table gives mathematical roles, not a substitute for their hypotheses or proofs. Archive aliases are resolved to exact filenames and hashes in the support README.
\begin{center}\small
\begin{tabular}{p{0.12\linewidth}p{0.37\linewidth}p{0.42\linewidth}}
\toprule
Claim&Mathematical content&Primary support\\
\midrule
P02.1&The marked tangent problem, common frame, and rank/smoothability bridge&Original-operator definitions and independent receiving audits; Sections~\ref{sec:chart}--\ref{sec:frame}.\\[3pt]
P02.2&Exactly $50$ exceptional pairs, rank $77$ there and $78$ elsewhere&A084 elimination, modular irreducibility, eight-pivot inverse certificate and original full kernel; Section~\ref{sec:thirteen}.\\[3pt]
P02.3&An explicit smoothing at every exceptional pair&A084 exact forcing and full associativity receipt; degree-$50$ field proof and good trace reduction (sign covariance follows separately); Section~\ref{sec:smoothing}.\\[3pt]
P02.4&Full rank and nonsmoothability for every $d\ge14$&A085--A088 lower-dimensional certificates; sharp-threshold archive for $18$--$21$; nested uniform archive for $22$--$26$ and the Wronskian data; Sections~\ref{sec:tail}--\ref{sec:finite}.\\
\bottomrule
\end{tabular}
\end{center}
The exact report path from the support root is
\supppath{Verification_and_Reproducibility_Report.md}.
The root \supppath{README.md} supplies the portable extraction, light-check, mathematical replay and build commands. Large coefficients and execution histories remain in the companion so that the article can explain the reductions, exceptional arithmetic, and geometry in their natural order.

\end{document}